\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,headsep=7mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={A proof of the Erd\H{o}s\textendash{}Heilbronn conjecture on product-one-free sets over finite nonabelian groups},
 pdfauthor={Guoqing Wang and Xiangneng Zeng},pdfsubject={Combinatorial number theory},
 pdfkeywords={Olson constant, product-one-free set, finite group, subset products}}
\makeatletter
\renewcommand{\keywordsname}{Keywords}
\renewcommand{\@setkeywords}{{\itshape\keywordsname:}\enspace\@keywords\@addpunct.}
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{%
 \textup{2020} Mathematics Subject Classification}}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{conjecture}{Conjecture}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\Ol}{\mathsf{Ol}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\wh}[1]{W_h(#1)}
\allowdisplaybreaks[1]
\title[The Erd\H{o}s--Heilbronn conjecture on product-one-free sets]%
{A proof of the Erd\H{o}s--Heilbronn conjecture on product-one-free sets over finite nonabelian groups}
\author{Guoqing Wang}
\address{Guoqing Wang\newline
School of Mathematical Sciences\newline
Tiangong University\newline
Tianjin 300387, P.R. China}
\email{gqwang1979@aliyun.com}

\author{Xiangneng Zeng}
\address{Xiangneng Zeng\newline
Sino-French Institute of Nuclear Engineering and Technology\newline
Sun Yat-Sen University\newline
Guangzhou 510275, P.R. China}
\email{zengxneng@mail.sysu.edu.cn}

\date{}

\begin{document}

\begin{abstract}
Let $G$ be a finite group of order $n$. A subset $A$ of $G$ is called
\emph{product-one-free} if $1_G\notin\Pi(A)$, where $\Pi(A)$ is the set
of all nonempty products of pairwise distinct elements of $A$ taken in
arbitrary order. In 1964, Erd\H{o}s and Heilbronn \cite{EH} conjectured
that every product-one-free subset of a cyclic group of order $n$ has at
most $2\sqrt n$ elements and suggested that the same bound might hold for
nonabelian groups. In this paper, we prove the conjecture for every finite
group. More precisely, every product-one-free subset $A$ of $G$ satisfies
$|\Pi(A)|\ge\lceil |A|^2/4\rceil$ and hence $|A|\le2\sqrt{n-1}$.
Furthermore, for sufficiently large $|A|$, we prove the sharp bound
$|\Pi(A)|\ge\lfloor |A|^2/2\rfloor+1$ and characterize all cases of equality.
\end{abstract}

\maketitle

\section{Introduction}
Let $G$ be a finite group with identity $1$. For $A\subseteq G$ put
$\Pi(A)=\{a_1\cdots a_r:r\ge1,\ a_i\in A,\ a_i\ne a_j\ \text{for }i\ne j\}$.
We call $A$ \emph{product-one-free} if $1\notin\Pi(A)$.

In 1964, Erd\H{o}s and Heilbronn \cite[Conjecture~3]{EH} conjectured
that any set of more than $2\sqrt n$ elements of a cyclic group of order
$n$ contains a nonempty subset whose product is the identity.
They suggested that the same conclusion might hold for finite abelian
groups and possibly even for nonabelian groups, provided the chosen
elements may be multiplied in a suitable order. Olson \cite{Olson75}
proved that every product-one-free subset of a finite group $G$ has
size less than $3\sqrt{|G|}$.

The Olson constant $\Ol(G)$ is the least positive integer $k$ such
that $G$ has no \mbox{product-one-free} subset of size $k$
(see \cite[p.~2]{BM}). In terms of this constant, the conjecture
for arbitrary finite groups takes the following form.

\begin{conjecture}[Erd\H{o}s--Heilbronn, 1964, \cite{EH}]
For every finite group $G$,
$$
 \Ol(G)\le \floor{2\sqrt{|G|}}+1.
$$
\end{conjecture}

Estimates for the number of distinct subset sums play a central role
in zero-sum theory and, more generally, in additive combinatorics.
In 1972, Eggleton and Erd\H{o}s \cite{EE} asked for the minimum number
of distinct nonempty subset sums of a zero-sum-free set $A$ of prescribed
cardinality as the ambient finite abelian group $G$ varies. They
conjectured that this minimum can always be attained in a cyclic
group \cite[p.~116]{EE}.

In a recent breakthrough, Han, Liu and Zhong (see \cite{HLZ,Liu})
proved the Eggleton--Erd\H{o}s conjecture for all sufficiently large
$|A|$. They showed that the cyclic examples of Eggleton and Erd\H{o}s
attain the minimum $\floor{|A|^2/2}+1$. They also solved the inverse
problem by characterizing all sets attaining this minimum.

Let $G$ be a finite abelian group and let $C$ be a cyclic group of the
same order. For sufficiently large $|G|$, Han, Liu and Zhong
\cite[Theorem~1.2]{HLZ} also determined $\Ol(C)$ and proved that
$$
 \Ol(G)\le\Ol(C)\le\ceil{\sqrt{2|G|}}.
$$
The first inequality confirms Subocz's conjecture for sufficiently
large group orders.

In particular, these deep results of Han, Liu and Zhong settle
the Erd\H{o}s--Heilbronn conjecture for all finite abelian groups
of sufficiently large order. The nonabelian case of the
Erd\H{o}s--Heilbronn conjecture remained open. Our contribution
is to settle this remaining case for finite nonabelian groups
of arbitrary order.

\begin{theorem}\label{thm:uniform}
Every product-one-free subset $A$ of a finite group $G$ satisfies
$$
 |\Pi(A)|\ge \ceil{\frac{|A|^2}{4}}.
$$
Consequently $\Ol(G)\le\floor{2\sqrt{|G|-1}}+1$.
\end{theorem}

Eggleton and Erd\H{o}s \cite[p.~116]{EE} also asked whether their
results carry over to nonabelian groups. Here a single subset may
yield several distinct products as the order of its elements varies.
The next two theorems show that the minimum remains the same and that
equality can occur even when $A$ generates a nonabelian group.
For abelian groups both theorems are due to Han, Liu and Zhong
\cite[Theorem~1.1]{HLZ}.

\begin{theorem}\label{th:main}
There is an absolute integer $d_0$ such that every product-one-free
subset $A$ of a finite group with $|A|\ge d_0$ satisfies
$$
 |\Pi(A)|\ge \floor{\frac{|A|^2}{2}}+1.
$$
Equality is attained for every cardinality at least $d_0$.
\end{theorem}

\begin{theorem}\label{th:inverse}
For $|A|\ge d_0$, equality in Theorem~\ref{th:main} holds precisely for the
following sets, where we take $G=\gen A$. There is a surjective homomorphism
$\pi:G\to\ZZ/q\ZZ$ with kernel $H$ of order $h\in\{2,4,6\}$ and
\begin{equation}\label{eq:form}
 A=B\ \sqcup\ \bigsqcup_{j=1}^{s}\pi^{-1}(j)\ \sqcup\ E ,
 \qquad B\subseteq H\ \text{product-one-free},\qquad |B|=h/2 .
\end{equation}
Here $s\ge0$, and either $E=\varnothing$ or $h=2$ and $E$ consists of
one element of $\pi^{-1}(s+1)$. In both cases
$$
 q>h\,s(s+1)/2+|E|(s+1).
$$
\end{theorem}

Banakh \cite{Banakh} asks whether every product-one-free subset of a finite group $G$
has size strictly less than $\sqrt{2|G|}$. Theorem~\ref{th:main}
answers this question for groups of sufficiently large order.

\begin{corollary}\label{cor:olson}
For every finite group $G$ of sufficiently large order,
$$
 \Ol(G)\le \ceil{\sqrt{2(|G|-1)}}.
$$
\end{corollary}
\begin{proof}
Let $A$ be a product-one-free subset of $G$. If $|A|\ge d_0$,
Theorem~\ref{th:main} gives $\floor{|A|^2/2}+1\le |G|-1$, so
$|A|^2<2(|G|-1)$. If $|A|<d_0$, the same inequality holds once
$|G|$ is sufficiently large.
\end{proof}

\section{Translation boundaries and involutions}\label{sec:basic}

From now on we abbreviate \emph{product-one-free} to \emph{free}.
We write $\Pi_0(A)=\Pi(A)\cup\{1\}$ when we allow the empty product.
Thus $|\Pi_0(A)|=|\Pi(A)|+1$ for every free set $A$.
For subsets $X,Y$ of $G$ we write $XY=\{xy:x\in X,\ y\in Y\}$ and $X^{-1}=\{x^{-1}:x\in X\}$.

\begin{lemma}\label{lem:blocks}
Let $A_1,\ldots,A_r$ be pairwise disjoint subsets of a free set. If
$1\in X_i\subseteq \Pi_0(A_i)$ for $1\le i\le r$, then
$$
 |X_1\cdots X_r|\ge 1+\sum_{i=1}^r(|X_i|-1).
$$
In particular, for disjoint subsets $U,V$ of a free set,
\begin{equation}\label{eq:blocks}
 \Pi_0(U)\cap \Pi_0(V)^{-1}=\{1\},\qquad |\Pi(U\cup V)|\ge |\Pi(U)|+|\Pi(V)|.
\end{equation}
\end{lemma}

\begin{proof}
The identity in the product has only the trivial representation by freeness.
The same holds for every initial product. It therefore suffices to use the
unique-representation theorem of Kemperman and Wehn
\cite[Theorem~2.1]{Olson75}. We recall the argument in the form needed here.

Suppose $1\in X\cap Y$ and $X\cap Y^{-1}=\{1\}$. If $|XY|<|X|+|Y|-1$, choose a
counterexample in the fixed finite group maximizing first $|X|+|Y|$, then $|X|$.
Since $X\cup Y\subseteq XY$, some $x\ne1$ belongs to both. Consider
$$
 (X\cup Xx,\ Y\cap x^{-1}Y),\qquad
 (X\cap Xx^{-1},\ Y\cup xY).
$$
Both products are contained in $XY$ since $x(Y\cap x^{-1}Y)\subseteq Y$ and
$(X\cap Xx^{-1})x\subseteq X$. Both pairs still have $1$ in each factor and
preserve uniqueness. For instance if $(ux)v=1$ in the first product, then $u=1$
and $xv=1$, impossible since $x^{-1}\notin Y$. In the second product $u(xv)=1$
would give $ux=1$ and $v=1$, impossible since $x^{-1}\notin X$. The two sums of
sizes add to $2(|X|+|Y|)$ by translation. Hence at least one sum increases or
both stay equal. In the latter case the first pair enlarges $X$ since $Xx=X$
would imply $x^{-1}\in X$. This contradicts maximality.
\end{proof}

\begin{lemma}\label{lem:linear}
Every nonempty free set $C$ of size $c$ satisfies
\begin{equation}\label{eq:lin}
 |\Pi(C)|\ge 2c-1.
\end{equation}
\end{lemma}
\begin{proof}
Remove noncommuting pairs until a commuting set remains. Each removed pair $x,y$
gives four distinct products $x,y,xy,yx$. If no remainder is left,
\eqref{eq:blocks} already gives $|\Pi(C)|\ge2c$. Otherwise \eqref{eq:blocks} reduces
\eqref{eq:lin} to the commuting remainder. Write its operation additively and its
size as $b$.

We first show that we may order its elements $x_1,\ldots,x_b$ so that
$x_i+x_{i+2}\ne x_{i+1}$ for all possible $i$. For $b\ge3$, in a uniformly random
ordering the first two entries of any such triple determine at most one bad third
entry. Some ordered pair admits no such third. Otherwise every difference of
distinct letters and its negative would be letters. Freeness forces each such
difference to be its own negative. Every letter $y$ is itself a difference
$x-(x-y)$ of distinct letters, hence an involution. Now $x,y,y-x$ are distinct by
the assumption on third entries and sum to $2y=0$, a contradiction. Thus the
expected number of bad triples is strictly less than $(b-2)/(b-2)=1$. For $b\le2$
any order works.

Take the prefixes $p_0=0,p_1,\ldots,p_b$ and the $b-1$ sums $p_{i-1}+x_{i+1}$,
$1\le i<b$. Strictly nested subsets give different sums by freeness. The only
incomparable pairs of supports occur when comparing $p_{i-1}+x_{i+1}$ with $p_i$
or comparing two consecutive extra sums. Equality would give $x_i=x_{i+1}$ or
$x_i+x_{i+2}=x_{i+1}$. Hence we have $2b$ inclusive sums, proving \eqref{eq:lin}.
\end{proof}

We now estimate the growth of the product set as elements are added.
Let $A$ be a free set and put $d=|A|$. We may replace $G$ by $\gen A$
when estimating $|\Pi(A)|$.
Let $a_1,\ldots,a_i$ be the elements chosen so far and write
$$
 A_i=\{a_1,\ldots,a_i\},\quad B_i=\Pi_0(A_i),\quad s_i=|B_i|,\quad
 C_i=A\setminus A_i,\quad c_i=d-i .
$$
In particular $s_0=1$. The prefix records the elements chosen, with all
permutations still available for their products. We usually suppress
the index on $B_i,C_i,c_i$. For $i<d$, set
$$
 H=\gen C,\qquad S=\{1\}\cup C\cup C^{-1},\qquad
 b=\min\{|B|,|G\setminus B|\}.
$$
If $C$ contains $p$ involutions, then $\ell=|S|-1=2c-p$. Indeed, two
distinct inverse elements cannot both belong to a free set.
By \eqref{eq:blocks},
\begin{equation}\label{eq:completion}
 b\ge\min\{s_i,|\Pi(C)|\},\qquad |\Pi(A)|\ge s_i-1+|\Pi(C)|.
\end{equation}

Following Olson \cite{Olson75}, we stop if $|H|<2b$. In this case
$H$ is a proper subgroup of $G=\gen A$. Let $v$ be the last position
among those chosen with $a_v\notin H$. All $d-v$ elements of
$T=A\setminus A_v$ lie in $H$, and $\Pi_0(T)$ and $a_v\Pi_0(T)$ lie in disjoint
cosets. Apply \eqref{eq:blocks} to $A_{v-1}$ and $\{a_v\}\cup T$ to obtain
\begin{equation}\label{eq:stop}
 |\Pi(A)|\ge s_{v-1}+2|\Pi(T)|.
\end{equation}
This also applies when some of the earlier choices were prescribed.

If the stopping rule does not apply, we use the translation boundary
to choose the next element. For $g\in G$ put
$$
 \lambda_B(g)=|Bg\setminus B|,\qquad M=\max_{x\in C}\lambda_B(x).
$$
At a greedy step we choose a maximizer $x$, so $s_{i+1}\ge s_i+M$ since
$B\cup Bx\subseteq B_{i+1}$. The quantity $\lambda_B(g)$ is half the size of
the symmetric difference of $Bg$ and $B$. It is unchanged on replacing
$B$ by its complement or $g$ by $g^{-1}$. Comparing $Buv,Bv,B$ gives
$\lambda_B(uv)\le\lambda_B(u)+\lambda_B(v)$. The same properties
hold for the left boundary $|gB\setminus B|$ by applying the right
boundary estimates to $B^{-1}$.
Word lengths in $S$ allow repetitions, even though the products counted
by $|\Pi(A)|$ do not.

\begin{lemma}\label{lem:boundary}
If $z$ distinct nonidentity elements of $H$ have total word length at most $W$
in $S$, then
\begin{equation}\label{eq:sum}
 MW\ge b(z-b+1).
\end{equation}
Suppose $|H|\ge2b$ and there are real numbers $L,k>0$ such that
$|S^{j+1}|\ge\min(|H|,1+L+jk)$ for every integer $j\ge0$.
For $z=2b-1$ the sum $W$ of the $z$ shortest lengths of distinct
nonidentity elements satisfies $MW\ge b^2$ and
\begin{equation}\label{eq:layers}
 W\le z+\sum_{j\ge0}(z-L-jk)_+
 \le z+\frac{(z-L+k/2)_+^2}{2k},
 \qquad x_+=\max(x,0).
\end{equation}
\end{lemma}
\begin{proof}
Let $Y$ be the smaller of $B$ and $G\setminus B$ (either in case of a tie). Counting ordered pairs
of different points of $Y$ gives $\sum_{g\ne1}|Yg\cap Y|=b(b-1)$.
The sum of the boundaries of the $z$ elements is at least $bz-b(b-1)$,
and each boundary is at most $M$ times the word length. This proves
\eqref{eq:sum}. For \eqref{eq:layers}, the summand indexed by $j$ bounds
the number of the selected lengths exceeding $j+1$. By convexity, the
value of $(z-L-tk)_+$ at $j$ is at most its integral over the unit interval
centered at $j$. Integrating from $-1/2$ to infinity gives the last inequality.
\end{proof}

To apply Lemma~\ref{lem:boundary}, we need a lower bound for the growth
of powers of a symmetric set. Let $S=S^{-1}$ be any generating set of a finite group $H$ with $1\in S$.
For $S\ne H$ define
$$
 \kappa(S)=\min_{\varnothing\ne X\subset H,\ XS\ne H}(|XS|-|X|).
$$
For $S=H$ put $\kappa(S)=+\infty$. In either case, if $0<k\le\kappa(S)$
and $0<L\le |S|-1$, then the growth hypothesis of
Lemma~\ref{lem:boundary} follows by induction. We will use the following
symmetric case of Hamidoune's method \cite[Section~2]{Ham}.

\begin{lemma}\label{lem:atom}
Suppose $S\ne H$. A minimizer of least cardinality, translated on the left
to contain $1$, is a subgroup $K$ of $H$. If $h=|K|$ and $KS$ has $t$
right $K$-cosets other than $K$, then
$$
 \kappa(S)=th\ge 2|S|/3.
$$
When $t=1$, at most $h/2$ elements of $S$ lie outside $K$.
\end{lemma}
\begin{proof}
Let $K$ denote the translated minimizer and write $\kappa=\kappa(S)$.
Write $h=|K|$. The exterior $E=H\setminus KS$ has $ES$ disjoint from $K$ by
symmetry, so $|ES|-|E|\le |H|-h-|E|=\kappa$. Thus $E$ too is a minimizer, giving
$|E|\ge h$ and $|H|\ge2h+\kappa$. If $Z=K\cap gK$ is nonempty then
$|ZS|\ge|Z|+\kappa$. Consequently
$$
 |(K\cup gK)S|\le2(h+\kappa)-|ZS|\le 2h+\kappa-|Z|<|H|.
$$
Applying minimality to the union forces equality in $|ZS|\ge|Z|+\kappa$. Thus
$Z=K=gK$ by the minimal size. This holds for each $g\in K$ and proves the assertion.

Let $KS$ meet $t$ right cosets $Kx$ other than $K$. Then $\kappa=th$ and $t\ge1$.
If $t=1$, the external part of $S$ lies in $Kx\cap x^{-1}K$ by symmetry. This
intersection has at most $h/2$ points. Indeed translating a common point to $1$
on the right gives the intersection of $K$ and $x^{-1}Kx$. If it had more than
$h/2$ points, the two subgroups would coincide by Lagrange's theorem, and hence
so would the cosets. But $Kx=x^{-1}K$ would imply that $x$ normalizes $K$ and
$x^2\in K$, making $KS$ a subgroup, contrary to generation and $KS\ne H$. If
$t\ge2$, simply use $|S|\le(t+1)h$.
In both cases $|S|\le3th/2$.
\end{proof}

Each involution in $C$ contributes only one element to $C\cup C^{-1}$.
We bound the number of such elements in a counterexample to
Theorem~\ref{thm:uniform}.

\begin{lemma}\label{lem:invs}
If $A$ is free, $d=|A|\ge8$, and $|\Pi(A)|<d^2/4$, then the number $q$ of
involutions in $A$ satisfies $q\le\floor{d/4}$.
\end{lemma}
\begin{proof}
Let $I$ be the $q$ involutions in $A$ and put $m=d-q$. Write
$p_0=1,p_1,\ldots,p_m$ for the prefixes of any ordering of $A\setminus I$. Write
$l=m+1$ for the number of prefixes. For $i<j$ the element $p_i^{-1}p_j$ is a
nonempty interval product. Consequently
\begin{equation}\label{eq:prefix}
 p_i^{-1}p_j\notin \Pi_0(I)\qquad(i\ne j),
\end{equation}
since $\Pi_0(I)$ is closed under inversion by reversal. Thus the $l(q+1)$ entries
$p_i x$, $x\in I\cup\{1\}$, are distinct. More generally one may use any set of
distinct columns $x\in \Pi_0(I)$ for which every ratio $xy^{-1}$ lies in $\Pi_0(I)$.

For distinct $a,b\in I$, $ab\notin I\cup\{1\}$ by freeness and cancellation. A
fixed value has at most three ordered representations $ab$. Indeed draw the arcs
$a\to b$. Each vertex has indegree and outdegree at most one, and any two arcs
meet since $ab=uv$ on disjoint endpoints would give the forbidden product
$abvu=1$. Opposite arcs leave no room for another arc. Otherwise the underlying
edges meet pairwise and have maximum degree two, so there are at most three.

If $ab=p_i x$ with $x\in I\cup\{1\}$ then $i>0$ and $x=a$, since otherwise
$p_i=abx$ reduces to a word in $\Pi_0(I)$. Each of the $mq$ possible cells therefore
fixes $a$ and hence $b$. Counting remaining pairs outside the array gives
\begin{equation}\label{eq:arcs}
 |\Pi(A)|\ge d+qm+\tfrac13\max\{0,q(q-m-1)\}.
\end{equation}
When $q\ge m$, twelve times the excess over $d^2/4$ is at least
$(q-m)(q+3m)+8q+12m>0$. Thus $q<m$ whenever $|\Pi(A)|<d^2/4$.

To enlarge the array, form a graph on $I$ by joining distinct $a,b$ if $aba\in I$ or $bab\in I$. Take a maximal matching
of $r$ edges and let $U$ be the $u=q-2r$ unmatched vertices. For each matched
pair orient it so that $aba\in I$, and add the column $ab$. These columns are
distinct by disjointness of matched pairs and freeness. All required ratios lie
in $\Pi_0(I)$. Disjoint supports give this immediately, and against the singleton
columns $a,b$ the ratios are $aba$ and $a$. The reverse ratios follow by
inversion. We now have $l(q+1+r)$ distinct entries.

On $U$ the ordered products $ab$ with $a\ne b$ are injective. Disjoint equalities
are impossible. A common first or last letter cancels. A cross equality $ab=bc$
gives $bab=c\in I$, an edge, also when $c=a$. The other cross equality is the
same after interchanging the products. Maximality excludes all these edges.

Consider the $lu(u-1)$ entries
$$
 p_i ab,\qquad a,b\in U,\quad a\ne b.
$$
No such entry hits a matched column or the identity column, by \eqref{eq:prefix}
and disjoint supports, or by freeness within a single row. An equality
$p_i ab=p_j x$ with $x\in I$ requires $i\ne j$, and $p_i^{-1}p_j=abx$. Unless
$x=a$, this is a product in $\Pi_0(I)$, after cancelling $bb$ if necessary. Thus
every collision requires
$$
 p_i^{-1}p_j=aba.
$$

To count these collisions, for each fixed $a\in U$, join $i,j$ by an edge labelled $b$ whenever this
equality holds with $b\in U\setminus\{a\}$. The graph is simple and undirected
because conjugation is injective and the ratios are involutions. Labels incident
at a vertex are distinct since the prefixes are distinct.

The labels around a cycle multiply to $1$ by telescoping and conjugation by $a$.
A triangle would have three distinct labels, violating freeness. A four-cycle
with successive labels $b,c,e,f$ would give $bc=fe$. Injectivity on ordered pairs
in $U$ gives $b=f$, contradicting distinct incident labels.

From any vertex the paths of length one or two without immediate backtracking
have distinct endpoints other than the starting vertex. Hence
$\sum_{w\sim v}\deg(w)\le l-1$. Summing over $v$ yields
$\sum_v\deg(v)^2\le l(l-1)$. Cauchy--Schwarz bounds the number of ordered
adjacent pairs by $l\sqrt{l-1}$. Each ordered adjacent pair accounts for at most
one collision for this fixed $a$.

Summing over $a\in U$, we see that at most $ul\sqrt m$ entries hit the enlarged array. For a fixed last letter $b$,
all $p_i ab$ are distinct by right cancellation and the original array. Thus any
surviving value occurs at most $u$ times. Including the base array we obtain
\begin{equation}\label{eq:grid}
 |\Pi_0(A)|\ge l\left(q+1+r+\max\{0,u-1-\sqrt m\}\right)
 \ge \frac{m+1}{2}(3q+1-\sqrt m).
\end{equation}
For $u=0$ the base array alone suffices. The second inequality uses $\max(0,z)\ge z/2$.

If $q\ge(d+1)/4$, then $(m+1)/3\le q<m$. The expression
$$
 2(m+1)(3q+1-\sqrt m)-(m+q)^2-4
$$
increases with $q$ in this interval. At its left endpoint nine times the expression is
$2(m-\tfrac92\sqrt m+1)^2+\tfrac32m-3\ge0$, as $m>d/2\ge4$. By \eqref{eq:grid}
this gives $|\Pi(A)|\ge d^2/4$. This contradiction gives $q\le\floor{d/4}$.
\end{proof}

\section{Proof of the uniform bound}\label{sec:uniform}
We first estimate the growth of the symmetric set associated with the
unused elements. Let $C$ be a nonempty free set of size $c$ containing $p$ involutions.
As before, put $H=\gen C$, $S=\{1\}\cup C\cup C^{-1}$ and $\ell=2c-p$.
We write $\kappa=\kappa(S)$. When $S\ne H$, let $K,h,t$ be as in
Lemma~\ref{lem:atom}. We call the $t$ right cosets of $K$ in
$KS\setminus K$ \emph{external}. An external coset is \emph{mixed} if
it meets both $C$ and $C^{-1}$, and \emph{pure} otherwise.

\begin{lemma}\label{lem:weak}
We have
\begin{equation}\label{eq:bound}
 \kappa\ge\max\left\{\frac{2(\ell+1)}3,\
        \min\left(\frac{4c}3,\frac{8c-3p-4}5\right)\right\}.
\end{equation}
\end{lemma}
\begin{proof}
We may suppose $S\ne H$. The first bound is Lemma~\ref{lem:atom}.
Write $a=|C\cap K|$, $f=|\Pi(C\cap K)|\ge\max(a,2a-1)$ and $e=|S\setminus K|$. Then
$h\ge1+f\ge2a$ and $\kappa\ge e\ge 2c-p-2a$. Let $u$ count the mixed cosets.

Each mixed coset has at most $h-f$ members of $C$ and at most $h-f$ members of
$C^{-1}$. Fix $z$ there in $C^{-1}$ and vary $y$ there in $C$. The distinct
products $yz^{-1}$ lie in $K$. Except possibly for $y=z^{-1}$, the two letters
are distinct and outside $K$, so the products avoid $\Pi_0(C\cap K)^{-1}$, of size
$1+f$. This gives $h-(1+f)+1=h-f$. Fixing $y$ instead proves the other bound.

If $u=0$, then $e=2(c-a)$. For $t=1$, $e\le h/2$, giving $c\le3h/4$. For
$t\ge2$, $c\le(h+\kappa)/2\le3\kappa/4$.

If $u=1$ and $t\ge2$, one sign occupies at most $\floor{(t-1)/2}$ pure cosets.
Thus $c\le a+h-f+\floor{(t-1)/2}h\le\ceil{t/2}h\le2\kappa/3$.

If $u=t=1$, then $h\ge c-a+f\ge c+a-1$ and $h\ge2e\ge4c-4a-2p$. Adding four
times the first bound to the second gives $5\kappa\ge8c-2p-4$.

Finally, if $u\ge2$, counting just $C$ gives $c-a\le\kappa-uf$, so $\kappa\ge c+3a-2$.
Adding twice this bound to three times $\kappa\ge2c-p-2a$ proves \eqref{eq:bound}.
\end{proof}

We will also need an estimate for products of a specified length.
\begin{lemma}\label{lem:fixed}
Let $X$ be any set of $n$ elements of a group. For $1\le j<n$, products
of exactly $j$ distinct elements of $X$ give at least
$\max(n-j+1,\ceil{(j+1)/2})\ge(n+2)/3$ distinct values.
\end{lemma}
\begin{proof}
Fixing $j-1$ initial factors gives the first bound. For the other one,
choose a list $x_1,\ldots,x_{j+1}$ of distinct elements. For $i<r$, equality
of the two products obtained by omitting positions $i$ and $r$, respectively,
is equivalent to
$$
 x_r=z^{-1}x_i z,\qquad z=x_{i+1}\cdots x_{r-1}.
$$
When choosing $x_r$ for $r\le\ceil{(j+1)/2}$, avoid these at most $r-1$
values among the $n-r+1>r-1$ remaining elements. Complete the list
arbitrarily. The first $\ceil{(j+1)/2}$ omissions now give distinct products.
\end{proof}

Put $D(c)=\ceil{c^2/4}$ and $F(c)=\max\{2c-1,D(c)\}$, so $F(0)=0$.

\begin{proposition}\label{prop:alt}
Let $c\ge18$, $p\le c/2$, and suppose every proper subset $X$ of $C$
satisfies $|\Pi(X)|\ge F(|X|)$. Then
\begin{equation}\label{eq:alt}
 \kappa\ge4c/3,\qquad
 \text{and either }\ \kappa\ge3c/2\quad\text{or}\quad |\Pi(C)|\ge4c^2/9-1.
\end{equation}
\end{proposition}
\begin{proof}
Suppose $S\ne H$ and retain $a,f,u$ from the proof of
Lemma~\ref{lem:weak}. If $a=0$ then $\kappa\ge\ell\ge3c/2$.
We may assume $a>0$.

Suppose first that $t=1$. Choose $x\in C\setminus K$. Symmetry gives $x^{-1}\in Kx$, so $x^2\in K$.
Put $J=K\cap x^{-1}Kx$. Then $x^2\in J$ and
$x^{-1}Jx=x^{-1}Kx\cap x^{-2}Kx^2=J$. Also
$Kx\cap x^{-1}K=Jx$ and $|J|\le h/2$ by Lemma~\ref{lem:atom}.
All external elements lie in $Jx$, so their products lie in $J\cup Jx$.
Their nonempty products avoid $\Pi_0(C\cap K)^{-1}$ by \eqref{eq:blocks}.
Counting in $K\cup Jx$ gives
$$
 3h/2\ge 1+F(a)+F(c-a)\ge 1+c^2/8\ge9c/4.
$$

Now suppose that $t\ge2$ and at least one external coset is mixed.
If $u=1$, the proof of Lemma~\ref{lem:weak} gives $\kappa\ge3c/2$.
If $u\ge2$, label the mixed cosets $D_1,\ldots,D_u$.
For each $j$ choose $z_j\in C\cap D_j^{-1}$. These choices are distinct.
Remove all the $z_j$ from each $C\cap D_i$, leaving $Y_i$.
The sets $\{1\}\cup Y_i z_i$ and $\Pi_0(C\cap K)$ are subsets of $K$
formed from pairwise disjoint sets of letters. Applying
Lemma~\ref{lem:blocks} to these sets gives
$1+f+\sum_i|Y_i|\le h$. The same estimate applies to $C^{-1}$.
Counting the sign with fewer pure cosets, we get
$$
 c\le a+h-1-f+u+\floor{(t-u)/2}h\le th/2+1,
$$
since $f\ge a$, $h\ge2$ and $u\ge2$. Thus $\kappa\ge2c-2$.

It remains to consider $t\ge2$ with all external cosets pure.
If $t\ge3$ then $c\le a+\floor{t/2}h\le 2th/3$. Suppose $t=2$.
By Lemma~\ref{lem:weak} and its proof in the case $u=0$ we have
$\kappa=2h\ge4c/3$. It remains to consider $h<3c/4$.
The $n=c-a$ external letters lie in one coset $Kx$ and their inverses
in the other $Ky$. Since $n>4h/3-a\ge5h/6$, the intersection
$Kx\cap y^{-1}K$ has more than $h/2$ elements. Translating a common
point to $1$ shows that the two cosets are equal. Thus $Kx=xK$.
Since $H$ is generated by $K$ and $x$, the subgroup $K$ is normal in $H$
and $H/K$ is cyclic.

Now $n\le h$ implies $a>h/3$, whence $n>4h/3-a>3h-6a$.
By Lemma~\ref{lem:fixed}, for $1\le j<n$ the $j$-fold products of
distinct external elements occupy at least $(n+2)/3\ge h-2a+1\ge h-f$
points of $Kx^j$. Multiplying these products on the left by
$\Pi_0(C\cap K)$, which has $f+1$ points, fills $Kx^j$ by the pigeonhole
principle. None of these cosets can equal $K$, since a nonempty product
would then be $1$. It follows that the order of $Kx$ in $H/K$ is at least
$n$. Counting the resulting disjoint cosets gives
$$
 |\Pi(C)|\ge f+h(n-1)\ge hc-h^2/2-1\ge4c^2/9-1 .
$$
The last two inequalities use $a\le h/2$, $f\ge2a-1$ and
$2c/3\le h<3c/4$.
\end{proof}

To prove Theorem~\ref{thm:uniform}, it suffices to show that
$|\Pi(A)|\ge |A|^2/4$ for every free set $A$. Indeed, since
$1\notin\Pi(A)$, this gives $|A|^2/4\le |G|-1$ and hence the stated
bound on $\Ol(G)$.

Suppose that $|\Pi(A)|<|A|^2/4$ and choose such a free set $A$ of least
cardinality $d$ over all finite groups. Replace $G$ by $\gen A$.
By Lemma~\ref{lem:linear} we have $d\ge8$, and
\begin{equation}\label{eq:F}
 |\Pi(X)|\ge F(|X|)\qquad(X\subsetneq A).
\end{equation}
In particular every nonempty proper tail satisfies the induction hypothesis
in Proposition~\ref{prop:alt}. Also $|\Pi_0(A)|\le D(d)$ by integrality.

Use the notation of Section~\ref{sec:basic}. At any nonempty proper prefix
it is enough to show $s_i-1+F(c)\ge D(d)$ by \eqref{eq:completion}.
To deal with the possibility that $|H|<2b$ at a later step, it suffices
to verify
\begin{equation}\label{eq:stopcheck}
 s_i+2F(c-1)\ge D(d)
\end{equation}
before every choice, including each prescribed choice. Indeed, if a stop
occurs, apply this inequality at the earlier position $i=v-1$ in
\eqref{eq:stop}.

Assume first that $d\ge52$. Take two letters using as many involutions as possible. Then $s_2\ge4$. Put
$c_0=d/2-4$ and choose greedily until $c=\floor{c_0}$. Before each such choice
$c\ge23$ and $p\le d/4-2<c/2$ by Lemma~\ref{lem:invs}. By
Proposition~\ref{prop:alt}, we may use \eqref{eq:layers} with
$$
 k=3c/2,\qquad L=2c-d/4.
$$
If $\kappa<3c/2$, stop instead with $|\Pi(A)|\ge s_i-2+4c^2/9$ by
\eqref{eq:alt} and \eqref{eq:blocks}. We check this bound and the stopping
condition \eqref{eq:stopcheck} below. All growth estimates are conditional
on reaching the indicated position.

To estimate the initial growth, set $h=\ceil{\log_2 d}$ and $t=h+9$. Since the first jump is at $65$ and later
ones are at least $64$ apart, $h\le6+(d-52)/13\le6d/52$. Through the choices at
$i\le h$, $\ell\ge1.5d$. For $2\le i\le h$, while $s_i<1.1d$, we have $b=s_i$
since $F(c)\ge c^2/4>1.1d$. Taking all $\ell$ directions of length one in
\eqref{eq:sum} gives
$$
 s_{i+1}\ge2s_i-s_i^2/(1.5d).
$$
Equivalently $1-s_{i+1}/(1.5d)\le(1-s_i/(1.5d))^2$ while $s_i<1.1d$. Unless
already past it, we obtain
$$
 s_{h+1}\ge1.5d\left[1-\left(1-\frac4{1.5d}\right)^{2^{h-1}}\right]
 \ge1.5d(1-e^{-4/3})>1.1d.
$$
For the last inequality the terms through degree five of $e^{4/3}$ already exceed $15/4$.

For the next eight steps, write $y=c/d$. For $b\ge vd$ with $v\ge1.10$, \eqref{eq:layers} gives
\begin{equation}\label{eq:v}
 W\le2b+\frac{(2b+d/4-5c/4)^2}{3c},\qquad
 \frac Md\ge\frac{0.75y}{1+(y+1)/(4v)+(5y-1)^2/(64v^2)}.
\end{equation}
The last expression increases with $v$ and $0<y\le1$. For $y$, the derivative has
the sign of $1+1/(4v)+(1-25y^2)/(64v^2)>0$.

At $i=h+j$, $y\ge(46-j)/52$. Until $i=t$ we have $c\ge37d/52$ and
$F(c)\ge c^2/4>4.94d$, so the complement suffices. In the table, row $j$ starts
with $s_i\ge Vd/100$ and adds at least $Ud/100$ by \eqref{eq:v}. For $r=46-j$,
clearing denominators gives the positive difference
$$
 \Delta=15600r V^2-U\big[10816 V^2+5200(r+52)V+625(5r-52)^2\big].
$$
$$
\begin{array}{c|rrrr|c|rrrr}
 j&r&V&U&\Delta&j&r&V&U&\Delta\\ \hline
 1&45&110&41&86607775&5&41&295&50&733438750\\
 2&44&151&46&27404864&6&40&345&50&965980000\\
 3&43&197&48&416352288&7&39&395&50&562558750\\
 4&42&245&50&98935000&8&38&445&49&1651175900
\end{array}
$$
This gives $s_t\ge4.94d$ whenever $t$ is reached.

For the remaining steps we claim that $M\ge2c/3$.
If $b\ge4.94d$ then \eqref{eq:v} gives $M\ge2c/3$ since
$1+0.5/4.94+0.25/4.94^2<9/8$. Otherwise $b\ge c^2/4$ by \eqref{eq:completion}.
Take $L=k=1.5c$ in \eqref{eq:layers} to obtain
$M\ge 0.75c(1+(1.5c-2)/c^2)^{-2}$. For $c\ge24$ this is at least $2c/3$ by
substitution at $24$ and monotonicity of the factor. For $c=23$ it exceeds $15$,
so $M\ge16$.

Summing these gains, we obtain for $i\ge t$
$$
 s_i-1\ge R(c):=4.94d-1+\big[(d-t)(d-t+1)-c(c+1)\big]/3.
$$
The function $R(c)+c^2/4$ decreases with $c\ge0$. Substituting $c=c_0$ and
$t\le15+(d-52)/13$, the excess over $d^2/4$ is at least
$$
 0.88+\tfrac{11}{650}(d-52)+\tfrac{107}{8112}(d-52)^2>0 .
$$
Hence \eqref{eq:completion} suffices at $c=\floor{c_0}$. To verify
\eqref{eq:stopcheck} and the extra stop from \eqref{eq:alt} for $i\ge t$, both
$R(c)+(c-1)^2/2$ and $R(c)+4c^2/9-1$ increase for $c\ge c_0\ge22$ and at $c_0$
dominate $R(c_0)+c_0^2/4$.

For $i<t$, if $c\ge3d/4$ then $(c-1)^2/2\ge d^2/4$ and $4c^2/9\ge d^2/4$. The
extra stop only applies after two choices. If $c<3d/4$, then $i>d/4$ and $d<64$,
since $t\le d/4$ for $d\ge64$ by the bound on $h$. Thus $h=6$ and $i>13$. The
table gives $s_i\ge3d$, and $c\ge37d/52$. Substitution gives
$3d-2+4c^2/9\ge d^2/4$ and $3d+(c-1)^2/2\ge d^2/4$ for $52\le d<64$. This checks
all stops by integrality.

For $8\le d\le51$, the same method works with integer gains. We give the
calculation in Appendix~\ref{app:small}. More precisely,
Proposition~\ref{prop:small} applies by \eqref{eq:F} and gives $|\Pi(A)|\ge D(d)$.
This contradicts the minimal choice of $A$ and completes the proof of
Theorem~\ref{thm:uniform}. \qed

\section{A cyclic quotient and an interval of full fibers}\label{sec:quotient}
We turn to Theorems~\ref{th:main} and~\ref{th:inverse}. We first
record three estimates.
For every subgroup $H$ of $G$ and every free set $A$, Theorem~\ref{thm:uniform}
applied to $A\cap H$ gives
\begin{equation}\label{eq:inside}
 |A\cap H|\le 2\sqrt{|H|-1}.
\end{equation}
We also record a consequence of the disjointness of distinct cosets.
For any subgroup $J$ with $B=A\cap J$ and any $x\in A\setminus J$,
\begin{equation}\label{eq:double}
 \Pi_0(B)\sqcup x\Pi_0(B)\subseteq \Pi_0(A).
\end{equation}

For a symmetric set $S$ containing $1$ we shall use the estimate
\begin{equation}\label{eq:balls}
 S^r\ne\gen S\quad\Longrightarrow\quad |S^r|\ge r|S|/3
 \qquad(r\ge1).
\end{equation}
In fact, if $S^r\ne\gen S$, Lemma~\ref{lem:atom} applied to $S$ in
$\gen S$ gives $|S^j|-|S^{j-1}|\ge 2|S|/3$ for $1\le j\le r$,
where $S^0=\{1\}$.

For small subgroups we need the following more precise information.

\begin{lemma}\label{lem:half}
If $B$ is free in a group $H$ of order $h$, then $a=|B|\le h/2$.
If $a=h/2$, then $h\in\{2,4,6\}$ and $\Pi_0(B)=H$.
\end{lemma}
\begin{proof}
For $a\le2$ the assertion follows by counting $1$, the elements of $B$
and, when $a=2$, their product. Suppose $a\ge3$ and $2a\ge h$.
Distinct inverse elements cannot both belong to $B$. Since
$|B\cup B^{-1}|\le h-1$, there is at least one involution in $B$.

If $x,y\in B$ are distinct involutions, take the $a-1$ prefixes $p_i$
of an ordering of $B\setminus\{x,y\}$, including the empty prefix.
The $3(a-1)$ products $p_i z$, $z\in\{1,x,y\}$, are distinct. Indeed
$p_i z=p_j w$ with $i<j$ would give $p_i^{-1}p_j=zw^{-1}$, an interval
product cancelled by a product of distinct letters from $\{x,y\}$,
possibly empty. Thus $3(a-1)\le h\le2a$, forcing $a=3$, $h=6$ and
$\Pi_0(B)=H$.

If $z$ is the only involution in $B$, then $2a-1\le h-1$, so $h=2a$
and $B\cup B^{-1}=H\setminus\{1\}$. Thus $z$ is the unique involution
of $H$, hence central. The images of $B\setminus\{z\}$ in $H/\gen z$
form a sequence of $a-1$ terms in a group of order $a$. No nonempty
product of distinct positions in any order can be the identity in the
quotient, since we could cancel its lift with $1$ or $z$.

In any ordering, the inclusive set of products of the first $j$ positions
grows by at least one at each step. If $D$ is the preceding set and $u$
the next term, then $u^{-1}\notin D$ and $1\in D$, so $Du\ne D$.
Consequently every increase is exactly one and the final set is the
whole quotient. Two different initial terms $u,v$ would already give
four distinct products $1,u,v,uv$. As any two positions may come first,
all images coincide. Each fiber has size two, hence $a-1\le2$.
The available factor $z$ gives both lifts of every quotient product,
so $\Pi_0(B)=H$.
\end{proof}

Put $F_*(d)=\floor{d^2/2}+2$. We will show that, for large $d$,
the inequality $|\Pi_0(A)|\le F_*(d)$ forces
equality and the description in Theorem~\ref{th:inverse}. For now suppose
that $A$ runs through a sequence of free sets, with $G=\gen A$ varying,
$d=|A|\to\infty$, and
\begin{equation}\label{eq:hyp}
 |\Pi_0(A)|\le F_*(d),\qquad |A\cap J|<9d/10\quad\text{for every }J<G.
\end{equation}
Here $J<G$ denotes a proper subgroup. We remove the second condition in
Section~\ref{sec:finish}. All asymptotic statements in the intervening
argument refer to this sequence.

We shall use two structure theorems, the first for groups of small
growth and the second for iterated sumsets in abelian groups.
By Tessera and Tointon \cite[Corollary~1.11]{TT}, there are absolute
$\varepsilon>0$ and $m_0$ such that, if $S$ is a symmetric generating
set containing $1$ and $m\ge m_0$ is an integer with
\begin{equation}\label{eq:tt}
 |S^m|\le\varepsilon m^2|S|,
\end{equation}
then $G$ has normal subgroups $L\le\Gamma$ with $L\subseteq S^m$,
$\Gamma/L$ cyclic and $[G:\Gamma]\le2$. This is their case of parameter
one, since a $1$-nilpotent group is generated by one element and
$|\mathrm{GL}_1(\ZZ)|=2$.

By Tao and Vu \cite[Theorem~1.21]{TV} with dimension parameter two,
there are positive integer
constants $C_0,C_1$ such that, for a nonempty set $X$ in a finite
abelian group and a positive integer $m$ satisfying
$m^2|X|\ge C_0|mX|$, there exist $x,x'$ and a symmetric coset
progression $Q$ of rank at most one with
\begin{equation}\label{eq:tv}
 x+Q\subseteq mX\subseteq x'+C_1Q .
\end{equation}
Here $mX$ means $m$-fold addition allowing repetitions. We can write
$Q=D+[-w,w]g$ for a subgroup $D$ and an integer $w\ge0$, with $w=0$
in rank zero. Intervals throughout the paper consist of integers.

We construct two small disjoint subsets of $A$ whose product sets are
nearly invariant under translation by the remaining letters.
Fix integers $b_0>2C_1+1$ and $C=2b_0+20$. Put
$$
 m=\ceil{d^{2/3}},\qquad \eta=\frac1{100Cm}.
$$
Starting with $U_1=\varnothing$, adjoin any unused $a\in A$ such that
$\lambda_{\Pi_0(U_1)}(a)>\eta |\Pi_0(U_1)|$, as long as possible.
Starting afresh with $U_2=\varnothing$, use only letters of $A\setminus U_1$
and the left boundary $|a\Pi_0(U_2)\setminus \Pi_0(U_2)|$ with the same threshold.
Each step increases the size of the corresponding product set by a factor
greater than $1+\eta$. By \eqref{eq:hyp},
$$
 |U_1|+|U_2|=O(m\log d)=o(d).
$$
Set $X_i=\Pi_0(U_i)$, $A'=A\setminus(U_1\cup U_2)$, $c=|A'|$ and
$S=\{1\}\cup A'\cup (A')^{-1}$. Thus $c=d-o(d)$ and $S$ generates $G$.
By the stopping conditions and subadditivity, for all $z\in S^{Cm}$,
\begin{equation}\label{eq:overlap}
 |X_1z\cap X_1|\ge0.99|X_1|,\qquad
 |zX_2\cap X_2|\ge0.99|X_2|.
\end{equation}
Summing over $z$ and counting ordered pairs gives
\begin{equation}\label{eq:ballupper}
 |S^{Cm}|\le \min(|X_1|,|X_2|)/0.99=O(d^2),\qquad S^{Cm}\ne G .
\end{equation}
Indeed, if the ball were $G$, both sets would have size greater than
$|G|/2$, so $X_1X_2=G$ by the pigeonhole principle. But $X_1X_2$ omits
the inverse of every letter in $A'$, since $U_1$ and $U_2$ are disjoint
and $A$ is free.

\begin{lemma}\label{lem:abelian}
Under \eqref{eq:hyp}, for all sufficiently large $d$ there is a normal
subgroup $L\subseteq S^{9m}$ of $G$ with $G/L$ abelian.
\end{lemma}
\begin{proof}
Since $m^2|S|\ge m^2c\gg d^{7/3}$, \eqref{eq:ballupper} implies
\eqref{eq:tt}. We obtain $L\subseteq S^m$ with $G/L$ containing a
cyclic normal subgroup $R$ of index at most two. Write $h=|L|$ and let
$X$ be the image of $S$ in $G/L$. If $G/L$ is abelian we are done.
Otherwise choose $y\in X\setminus R$. Conjugation by $y$ induces an
automorphism $\sigma$ of $R$ satisfying $\sigma^2=1$, since $y^2\in R$.

The symmetric set $T=R\cap X^2$ generates $R$. In fact $\gen T$ is
characteristic in the cyclic group $R$, hence normal in $G/L$. Since
$y^2\in T$ and $X\subseteq T\cup Ty$, the quotient by $\gen T$ has
order at most two. This proves the assertion and gives
$|T|\ge |X|/2\ge c/(2h)$.

Define homomorphisms $\phi_\pm(r)=r\sigma(r)^{\pm1}$ on $R$ and put
$T_\pm=\phi_\pm(T)\subseteq X^6$. The common kernel has order at most
two, since its elements square to $1$. Also $\sigma$ fixes $\phi_+(R)$
pointwise and inverts $\phi_-(R)$. Consequently
$$
 |T_+||T_-|\ge |T|/2,\qquad |\phi_+(R)\cap\phi_-(R)|\le2 .
$$
If $T_\pm^m\ne\phi_\pm(R)$ for both signs, then \eqref{eq:balls} in
the respective image groups gives
$$
 |S^{13m}|\ \ge\ h|T_+^mT_-^m|
 \ \ge\ \frac{hm^2}{18}|T_+||T_-|
 \ \ge\ \frac{m^2c}{72}.
$$
The first inequality lifts each word and then uses $L\subseteq S^m$
to include its entire fiber. The bound contradicts \eqref{eq:ballupper}.

We may therefore factor out one of the groups
$\phi_\pm(R)=T_\pm^m$, normal because it is characteristic in $R$.
For the minus sign the action becomes trivial, and the new quotient
is abelian. For the plus sign the action becomes inversion. The image
of $y^2$ is both fixed and inverted, so the central subgroup generated
by that image has order at most two. Factoring it out makes the quotient
dihedral or abelian. In either case the enlarged kernel lies in $S^{9m}$.
Indeed the first factor requires at most $6m$ letters, the power of
$y^2$ at most two more, and the original kernel at most $m$.

We now exclude the nonabelian dihedral case. Reuse $L,h,X$ for the enlarged kernel, its order and the image of $S$.
Suppose $G/L$ is nonabelian dihedral. Since $L\subseteq S^{9m}$, we
have $X^{2m}\ne G/L$ by \eqref{eq:ballupper}. Apply \eqref{eq:balls}
to $X^2$ and lift the resulting ball to obtain
\begin{equation}\label{eq:reflection}
 (hm/3)|X^2|\le h|X^{2m}|\le |S^{11m}|=O(d^2).
\end{equation}
The inverse image of the rotations is a proper subgroup. Hence at least
$d/10-o(d)$ letters of $A'$ project to reflections. Each reflection
fiber lies in the inverse image of a subgroup of order two, so it contains
$O(\sqrt h)$ letters by \eqref{eq:inside}. Thus
$|X^2|\ge |X|\gg d/\sqrt h$. By \eqref{eq:reflection},
$h=O(d^2/m^2)=o(d)$.

From the reflection letters remove pairs with equal images and quadruples
whose images multiply to $1$ in some order, until neither is possible.
There are at most $h-1$ disjoint blocks of these types. Indeed order
the blocks and choose one product in $L$ from each. The successive prefix
products, including $1$, are distinct by freeness. Thus we removed at most
$4(h-1)$ letters.

The remaining $r$ images are distinct reflections. Any given element has
at most three representations $uv$ by two distinct remaining reflections.
To see this, draw an arc $u\to v$ for each representation. The indegree
and outdegree are at most one by cancellation. Disjoint arcs would give
$uv=xy$ and hence $uvyx=1$, a forbidden quadruple. Opposite arcs preclude
a third arc. Otherwise the edges are pairwise intersecting with maximum
degree two, so there are at most three. We conclude that
$$
 r(r-1)\le3|X^2|,\qquad r=O(1+d/\sqrt{hm})=o(d).
$$
Including the removed letters still gives only $o(d)$ reflection letters,
a contradiction.
\end{proof}

We next adapt the progression argument of Liu \cite[Section~8]{Liu}
to obtain a cyclic quotient. We call a fiber \emph{full} in a set of
products if every element of the fiber belongs to that set.
Let $\rho:G\to G/L$ be the quotient from Lemma~\ref{lem:abelian}, and
write its target additively. For $X=\rho(S)$ we have
$$
 |L||X|\ge c,\qquad |L||mX|\le |S^{10m}|=O(d^2).
$$
Thus $m^2|X|/|mX|\to\infty$, and we may take $Q=D+[-w,w]g$ in
\eqref{eq:tv}. As $0\in X$ and $X=-X$, it follows that
$$
 X\subseteq 2C_1Q,\qquad Q\subseteq mX-mX=2mX .
$$
For the first inclusion use $X\subseteq mX$ and subtract $0\in mX$.
For the second, subtract $x$ from $x+Q\subseteq mX$, noting that
$x\in mX$. In particular $Q$ generates $G/L$. Define
$$
 H=\rho^{-1}(D),\qquad h=|H|,\qquad
 B_*=\rho^{-1}(b_0Q)\subseteq S^{(2b_0+9)m}\subseteq S^{Cm}.
$$
The first containment lifts the words and then includes $L$.

Averaging \eqref{eq:overlap} over $z\in B_*$ gives $u_i\in X_i$ with
$$
 |\{v\in B_*:u_1v\in X_1\}|\ge0.99|B_*|,\qquad
 |\{v\in B_*:vu_2\in X_2\}|\ge0.99|B_*|.
$$
Indeed, in the first average we count pairs $(u,v)\in X_1\times B_*$
with $uv\in X_1$, and similarly on the left for $X_2$.
Since $B_*\ne G$ by \eqref{eq:ballupper}, we have $w\ge1$ and $G/H$
is cyclic, generated by the image of $g$ under $G/L\to G/H$.
Identify that image with
$1\in\ZZ/q\ZZ$ and let $\pi:G\to\ZZ/q\ZZ$ be the resulting map. Then
$$
 B_*=\pi^{-1}([-b_0w,b_0w]\bmod q),\qquad q>2b_0w+1.
$$
For each $z\in B_*$ there are at least $h(b_0w+1)>|B_*|/2$ choices of
$v\in B_*$ with $v^{-1}z\in B_*$, by intersecting two intervals of
length $2b_0w+1$ in the integers and lifting. At most $0.02|B_*|$
choices fail one of $u_1v\in X_1$ and $(v^{-1}z)u_2\in X_2$.
Consequently
\begin{equation}\label{eq:full}
 u_1 B_* u_2\subseteq X_1X_2\subseteq \Pi_0(U_1\cup U_2).
\end{equation}
The product on the left consists of full fibers above a translate of
$[-b_0w,b_0w]$. The two density estimates were taken on opposite sides,
so no factors have been interchanged.

To extend this interval, we assign an integer height to each letter.
For each $a\in A$ use the integer $z_a$ in $(-q/2,q/2]$ representing
$\pi(a)$ and write $j_a=|z_a|$. For $a\in A'$ we have
$j_a\le2C_1w$, since $X\subseteq 2C_1Q$.
Keep one letter of $A'$ in reserve and append the other letters, one at
a time, to \eqref{eq:full}. More precisely, at each step retain the
previous products and their right translates by the next letter.
If the current interval of full fibers has length $\ell$ (number of
integers) and $j_a\le\ell$, the union contains the full fibers over
an interval of length $\ell+j_a$ before reduction modulo $q$. This
follows by taking the union of an interval and its translate by $z_a$.
The initial length exceeds $2C_1w$. No length can reach $q$, since
then the products would cover $G$ while the reserved letter is still unused.

Let $v$ be the number of nonzero heights appended in this way and $W'$
the sum of their absolute values. Put $a_0=|A\cap H|$. Then
\begin{equation}\label{eq:first}
 |\Pi_0(A)|\ge h(1+W'),\qquad v\ge d-a_0-o(d).
\end{equation}
Each positive integer $j$ occurs at most $h$ times among all the $j_a$.
Indeed the elements at height $j$ and the inverses of the elements at
height $-j$ lie in one fiber and are distinct by freeness. At $j=q/2$
only one sign is used.

For $v$ positive weights with capacity $h$ per integer, the least sum
is obtained by filling successive levels starting at one. With
$0\le b<h$ and $b\equiv v\pmod h$ it is
\begin{equation}\label{eq:capacity}
 \wh{v}=\sum_{\nu=1}^{v}\ceil{\nu/h},\qquad
 h\wh{v}=\frac{v^2+hv+b(h-b)}2 .
\end{equation}
In \eqref{eq:first} we have $v\ge d/10-o(d)$ by \eqref{eq:hyp}.
Since $hv\le |\Pi_0(A)|$, we get $h=O(d)$. By \eqref{eq:inside} we have
$a_0=O(\sqrt h)$, so $v=d-o(d)$. Now
$$
 \tfrac12(v^2+hv)\le hW'\le d^2/2+2
$$
implies $h=o(d)$.

Put $t=\floor{d/h}$, so $t\to\infty$. Also $q/t\to\infty$ because
$hq\ge |\Pi_0(A)|\ge v^2/2$. If $y$ of the $v$ weights in $W'$ exceed $t$,
apply \eqref{eq:capacity} separately to the other $v-y$ weights and to
the $y$ excesses over $t$. This gives
$$
 hW'\ge \tfrac12(v-y)^2+hty+\tfrac12 y^2
       \ge \tfrac12v^2+y^2-hy .
$$
Thus $y=o(d)$. In particular, if $n_j$ counts \emph{all} elements of
$A$ with $j_a=j$, then
\begin{equation}\label{eq:dense}
 \sum_{j=1}^t n_j=d-o(d),\qquad
 \sum_{j=1}^t(h-n_j)=o(d).
\end{equation}

\section{The sharp bound and the cases of equality}\label{sec:finish}
We retain the hypotheses \eqref{eq:hyp} and the notation of
Section~\ref{sec:quotient}. We now use the whole of $A$ to estimate the
total weight
$$
 W=\sum_{a\in A} j_a
$$
including the positions used to produce \eqref{eq:full}. We first give
the elementary interval argument used in \cite[Section~9]{Liu}.

\begin{lemma}\label{lem:integer}
Suppose $t\to\infty$ and $J\subseteq[1,t]$ misses $p=o(t)$ integers.
Write $V=\sum_{j\in J}j$. The integer subset sums of $J$ contain
$[e,V-e]$ for some $e=o(t)$.
\end{lemma}
\begin{proof}
Take $e=2p+3$ and $R=8p+12<t$. Every integer in $[e,2R-e]$ has at
least $p+1$ representations as a sum of two distinct integers of
$[1,R]$. Up to $R+1$ the number for a given sum $x$ is
$\floor{(x-1)/2}$, and the other half follows by reflection.
The pairs for each sum are disjoint, so at least one survives the
deletions. Append the elements $y_1<y_2<\cdots$ of $J$ above $R$.
Since $y_i\le R+p+i$ and the initial length $2R-2e+1$ is at least
$R+p+1$, each translated interval overlaps or touches the preceding
one. The interval now reaches at least $V-R(R+1)/2$. Since
$V=(1/2+o(1))t^2$ and $R=o(t)$, it overlaps its reflection under
$x\mapsto V-x$, which is also represented by taking complements.
\end{proof}

\begin{lemma}\label{lem:weight}
Under \eqref{eq:hyp} we have
\begin{equation}\label{eq:weight}
 |\Pi_0(A)|\ge h(1+W)-o(hd).
\end{equation}
\end{lemma}
\begin{proof}
For $1\le j\le t$ let $n_j^+$ and $n_j^-$ be the numbers of letters at
heights $j$ and $-j$. By \eqref{eq:dense}, all but $o(t)$ levels have
$n_j=n_j^++n_j^->3h/4$. Also
\begin{equation}\label{eq:minority}
 \sum_{j=1}^{t}\min(n_j^+,n_j^-)\le h-1 .
\end{equation}
Indeed we can form that many disjoint opposite-sign pairs whose products
belong to $H$. Order the pairs and fix an order within each pair. Their
successive prefix products, starting with $1$, must be distinct.
It follows that at most three levels with $n_j>3h/4$ can have both counts
at most $h/2$, since each such level contributes more than $h/4$ to
\eqref{eq:minority}.

Choose the first two distinct levels $j_1,j_2$ at which one sign occurs
more than $h/2$ times. Both are $o(t)$. Let $D_1,D_2$ be the corresponding
sets of letters of those signs. Then $D_1D_2$ is an entire $H$-fiber.
Indeed, for every $z$ in the fiber of the sum of the two signed heights,
$D_1$ and $zD_2^{-1}$ are subsets of the same fiber with sizes adding to
more than $h$. In what follows every product uses one letter from each of
$D_1,D_2$. We put aside all other letters at the two absolute heights.
The total weight of the two levels is at most $h(j_1+j_2)=o(d)$.

Take one letter at each other occupied absolute height up to $t$, and
let $J$ be the set of these heights. It misses only $o(t)$ integers, by
\eqref{eq:dense}. With $e,V$ as in Lemma~\ref{lem:integer}, the signed
integer subset sums of the chosen letters contain a translate of
$[e,V-e]$. Indeed, if the magnitudes of the negative letters sum to $Z$,
toggling the selection of those positions changes the set of unsigned
sums into its translate by $-Z$. This identity concerns only integer
sums of heights. For each signed sum choose one product of its actual
letters. Prepending $D_1D_2$ supplies the entire fiber of the shifted
sum. No letter has been inverted in $G$.

We have obtained an interval of $V-2e+1$ full fibers modulo $q$.
All its products are nonempty, so its length is less than $q$, since
otherwise the fiber containing $1$ would be full. Its length exceeds
$t$ for large $d$. Append, as in Section~\ref{sec:quotient}, every
remaining letter of magnitude at most $t$ except those of the two
reserved levels. Denote the resulting length by $\ell$ and put
$W_0=\sum_{j=1}^{t} j n_j$. Then
$$
 \ell=1+W_0-j_1 n_{j_1}-j_2 n_{j_2}-2e
     =1+W_0-o(d),\qquad
 h\ell\ge(1/2-o(1))d^2,
$$
where the inequality follows from \eqref{eq:dense}, \eqref{eq:capacity}
and $h=o(d)$.

Append the letters with $j_a>t$ one by one. If a magnitude exceeds the
current length, the interval and its translate are disjoint modulo $q$,
since $j_a\le q/2$. This would give at least $2h\ell>|\Pi_0(A)|$ products
by \eqref{eq:hyp}. Otherwise the length increases by the magnitude.
At every stage all products still use the two reserved levels, so the
length can never reach $q$. The final length is $1+W-o(d)$.
This proves \eqref{eq:weight}.
\end{proof}

We use the weight estimate to determine the possible orders of the kernel.
Put $a_0=|A\cap H|$ as before, and set $v_0=d-a_0$.
For $0\le b<h$ with $b\equiv v_0\pmod h$,
\eqref{eq:capacity} yields
\begin{equation}\label{eq:excess}
 h(1+\wh{v_0})=\frac{d^2}{2}+
 \left(\frac h2-a_0\right)d+h+
 \frac{a_0^2-ha_0+b(h-b)}{2}.
\end{equation}
Since $W\ge\wh{v_0}$, this expression is at most $d^2/2+2+o(hd)$
by \eqref{eq:weight}. If $h$ were unbounded we could pass to a
subsequence with $h\to\infty$. Then $a_0=O(\sqrt h)$ and $h=o(d)$,
so the excess over $d^2/2$ would be $(1/2+o(1))hd$, a contradiction.
Thus $h$ stays bounded. Lemma~\ref{lem:half} gives $a_0\le h/2$.
A strict inequality would give an excess at least $d/2-O(1)$, again
impossible. We have proved that eventually
\begin{equation}\label{eq:half}
 h\in\{2,4,6\},\qquad a_0=h/2,\qquad \Pi_0(A\cap H)=H,\qquad
 W-\wh{v_0}=o(d).
\end{equation}
The last assertion follows by combining \eqref{eq:weight} and
\eqref{eq:excess} with $|\Pi_0(A)|\le F_*(d)$.

By \eqref{eq:half}, every nonempty subset of $A\setminus H$ has
nonzero sum of its images under $\pi$. Otherwise its product in any
chosen order could be cancelled with elements of $A\cap H$. Hence the
sequence of exterior heights, with distinct positions even when images
coincide, has just one subset representing $0$ modulo $q$, namely the
empty subset. Moreover $|\Pi_0(A)|$ is exactly $h$ times the number of
inclusive subset sums of this sequence. Every lift is obtained by
prepending a product from $A\cap H$, and every product projects to
such a sum.

We give the endpoint argument of Liu \cite[Section~11]{Liu} in this
quotient. Toggling the negative positions shows that among the subset
sums of the positive weights $j_a$ for $a\in A\setminus H$ there is
a uniquely represented residue modulo $q$. Its representing subset is
exactly the set of originally negative positions.

All levels $1\le j\le R=\floor{d/(2h)}$ have $h$ copies for large $d$.
Indeed, missing a position at any such level raises the minimum weight
$\wh{v_0}$ by at least $\ceil{(v_0+1)/h}-j$, by deleting that position
from the ordered list with $h$ copies of every positive integer.
This would contradict \eqref{eq:half} since $h$ is bounded.
The largest weight is at most
$W-\wh{v_0-1}=\ceil{v_0/h}+o(d)=O(d)$.

Two copies of $1$ represent every integer in $[0,2]$ and represent
the interior twice. If a list has this property on $[0,T]$, adjoining
a weight $x$ with $1\le x\le T$ preserves it on $[0,T+x]$. Indeed
$[0,T]$ and $[x,T+x]$ overlap, and each point of the overlap can be
represented both with and without the new position. Append the rest of
the full levels up to $R$ in increasing order. At that point the total
is $hR(R+1)/2$, which exceeds every remaining weight for large $d$.
Appending them gives the whole interval $[0,W]$ with at least two
representations at every interior point.

If $W\ge q$, then the residues $1,\ldots,q-1$ have two representations
each, and $0$ has representatives at $0$ and $q$. This contradicts
uniqueness. Thus $W<q$, the only uniquely represented weights are the
two endpoints, and all original signs agree. Reversing the generator of
the cyclic quotient if necessary, we have all positive exterior heights.
In particular
\begin{equation}\label{eq:final}
 |\Pi_0(A)|=h(1+W)\ge
 \frac{d^2}{2}+h-\frac{h^2}{8}+\frac{b(h-b)}2 ,
\end{equation}
by \eqref{eq:excess}.

For $h=2,4,6$ the constants $h-h^2/8$ are respectively $3/2,2,3/2$.
By integrality, \eqref{eq:final} gives $|\Pi_0(A)|\ge F_*(d)$.
The hypothesis $|\Pi_0(A)|\le F_*(d)$ now forces equality and $W=\wh{v_0}$,
since the right side of \eqref{eq:final} is the integer $h(1+\wh{v_0})$.
For $h=4$ or $6$ any $b>0$ would make that integer strictly larger
than $F_*(d)$, so $b=0$. For $h=2$ both $b=0$ and $b=1$ give equality.
The minimum weight requires exactly $s=\floor{v_0/h}$ consecutive full
levels, followed by $b$ elements at level $s+1$. This proves
\eqref{eq:form} under \eqref{eq:hyp}.

We have proved that along every sequence satisfying \eqref{eq:hyp},
equality and the asserted description hold eventually. We now remove
the restriction on proper subgroups. Suppose there
were counterexamples with $d\to\infty$ and $|\Pi_0(A)|\le F_*(d)$, taking
$G=\gen A$ at the outset. Whenever a proper subgroup $J$ contains at
least $9d/10$ elements, replace $A$ by $A\cap J$ and $G$ by the subgroup
generated by the new set, updating $d$ at each step. By \eqref{eq:double}
each replacement decreases $|\Pi_0(A)|/d^2$ by a factor of at least
$2(9/10)^2>1$. Theorem~\ref{thm:uniform} gives $|\Pi_0(A)|/d^2\ge1/4$
at each step, so the number of replacements is bounded by an absolute
constant. Thus the final sizes still tend to infinity.
If even one replacement is needed along an infinite subsequence, the
final ratios there are eventually below $1/3$. This contradicts the
conclusion under \eqref{eq:hyp}, which gives final ratios tending to
$1/2$. With no replacements the same conclusion directly excludes a
counterexample. This proves the lower bound and the necessity of the
description for an absolute threshold.

Conversely, for any set of the form \eqref{eq:form}, the total positive weight
$W=hs(s+1)/2+|E|(s+1)$ is less than $q$. A nonempty identity product
would have to use only $B$, contrary to freeness. The exterior heights
give all integer subset sums in $[0,W]$, since each successive weight
is at most one more than the sum of the preceding weights. By
Lemma~\ref{lem:half}, $\Pi_0(B)=H$, so $|\Pi_0(A)|=h(1+W)$. Substituting
$d=h/2+hs+|E|$ gives $|\Pi_0(A)|=F_*(d)$ in all the stated cases.

Finally, for any large $d$ take $h=2$, $s=\floor{(d-1)/2}$, and
$|E|=d-1-2s$. Use the quotient of $\ZZ/(2q)\ZZ$ by its subgroup of
order two, where $q=W+1$, and take $B$ to consist of the unique
involution. This realizes equality and completes the proofs of
Theorems~\ref{th:main} and~\ref{th:inverse}. \qed

\appendix
\section{The finite part of the uniform estimate}\label{app:small}
\begin{proposition}\label{prop:small}
Let $8\le d\le51$. If $A$ is free of size $d$ and
$|\Pi(X)|\ge F(|X|)$ for every proper subset $X$ of $A$, then $|\Pi(A)|\ge D(d)$.
\end{proposition}
We argue by contradiction, so $|\Pi_0(A)|\le D(d)$ and
Lemma~\ref{lem:invs} applies. We continue to use the notation of
Section~\ref{sec:basic}. All estimates for a greedy step assume
$|H|\ge2b$. We check the stopping condition \eqref{eq:stopcheck} for all
positions at the end. The numerical choices below were found and checked
with computer assistance. We give the formulas and intermediate gains so that the
calculation can be checked by hand.

We first derive an integer lower bound for the gain at a greedy step.
Suppose $c\ge4$ and $Q$ is a nonnegative integer with $p\le Q$. Set
$P_0=\min(c,Q)$ and use the integers
$$
 L=2c-P_0,\qquad
 k=\ceil{\max\left\{\frac{2(L+1)}3,\min\left(\frac{4c}3,\frac{8c-3P_0-4}5\right)\right\}}.
$$
These are valid in \eqref{eq:layers} by \eqref{eq:bound}, with $4\le k\le L$ (the
second fraction in the minimum is at most $L$). Given a positive integer
$x\le b$, we claim
\begin{equation}\label{eq:rounded}
 M\ge\begin{cases}
 \ceil{x(L+1-x)/L},&2x\le L+1,\\[2pt]
 \ceil{T(x)},&2x>L+1,
 \end{cases}
 \quad
 T(y)=\frac{8ky^2}{8k(2y-1)+(4y-2-2L+k)^2}.
\end{equation}

For $2b\le L+1$, take $L$ directions of length one in \eqref{eq:sum}. The first
expression before rounding increases up to $(L+1)/2$. For $2b\ge L+1$,
\eqref{eq:layers} gives $M\ge T(b)$. The function $T$ increases for positive
arguments, since in its denominator the linear coefficient $8(3k-2L-2)$ and the
constant $4[(L+1-k/2)^2-2k]$ are nonnegative.

It remains to justify the first branch if $2x\le L+1<2b$. For $2b-1\le L+k$, the
sum in \eqref{eq:layers} gives $W\le4b-2-L$, so $M\ge b^2/(4b-2-L)\ge(L+2)/4$ by
$(2b-L-2)^2\ge0$. Beyond that range use $T((L+k+1)/2)\ge(L+2)/4$, equivalent to
$(k-1)^2\ge k(L+2)/8$. This follows from $L+2\le3k/2+1$ and $k\ge4$. Finally
$x(L+1-x)/L\le(L+2)/4+1/(4L)$. If $L$ is even, $x$ stays at least $1/2$ away from
the maximizing point $(L+1)/2$, removing $1/(4L)$. If $L$ is odd, $(L+2)/4$ is at
least $1/4$ below the next integer. In both cases rounding up gives at most
$\ceil{(L+2)/4}$. This proves \eqref{eq:rounded}.

The estimate simplifies once the prefix has at least $F(c)$ products.
If $b\ge F(c)$, $4\le c$ and $0\le Q\le9$ bounds the remaining involutions, we
can use the following gain, where $L=2c-\min(c,Q)$.
\begin{equation}\label{eq:gfinal}
 g_0=\begin{cases}
 \ceil{L/3},&Q\le2,\ c\le14,\\
 \floor{L/3}+1,&\text{otherwise},
 \end{cases}
 \qquad
 g=\begin{cases}
 g_0,&c<18,\\
 \max\{g_0,\floor{(2c-1)/3}\},&c\ge18.
 \end{cases}
\end{equation}
Indeed $2b-1\ge L$, so use real $k=2(L+1)/3$ in \eqref{eq:layers}. Expanding and
using $1/(1+u)\ge1-u$ gives
$$
 M\ge\frac{(L+1)b^2}{3b^2+(L+1)(L-2)/3}
 \ge\frac{L+1}3-\frac{(L+1)^2(L-2)}{27F(c)^2}.
$$
The subtracted term is less than $2/3$ in all cases. For $c=4,5,6,7$, taking
$L=2c$ bounds it by $486/1323,968/2187,1690/3267,2700/4563$, respectively. For
$c\ge8$ it is less than $128/(27c)$, which is also below $1/3$ when $c\ge15$.

For $Q\ge3$ we have $L\le2c-3$. The four numerators above then become
$108$, $320$, $700$ and $1296$, respectively. For $c\ge8$, putting $z=c-8$, we have
$$
 9c^4-16(2c-2)^2(2c-5)=9z^4+160z^3+960z^2+2304z+2368>0.
$$
This gives an error below $1/3$ as well. Thus rounding proves $M\ge g_0$.

For $c\ge18$, $p\le9\le c/2$ so \eqref{eq:alt} allows $k=4c/3$ unconditionally.
Use $L'=1.5c\le\ell$ and \eqref{eq:layers}. We get
$$
 M\ge\frac{(2c/3)b^2}{b^2+(c/2-1)b+[(5c/6+1)^2-8c/3]/4}
 \ge\frac{2c/3}{1+2/c}>\frac{2c-4}3.
$$
For the middle bound use $b\ge c^2/4$ and $(5c/6+1)^2-8c/3\le c^2$. This proves
the second part of \eqref{eq:gfinal}.

The calculation below uses \eqref{eq:gfinal} only after a prefix has at least
$F(c)$ inclusive products. Estimate \eqref{eq:completion} then gives the same
lower bound for $b$. The condition persists for all shorter tails since $F$ is
increasing and prefix products are retained.

The initial choices depend on whether the involutions commute.
The two cases correspond to the two groups of rows in
Table~\ref{tab:ranges}. Write $q$ for the
initial number of involutions and use $r_0$ for the size of a maximal
matching in the proof of Lemma~\ref{lem:invs}. In particular the array
there gives
$$
 |\Pi_0(A)|\ge (d-q+1)(q+1+r_0).
$$
If the involutions commute with one another, use rows 1--4. Take all of them
first, completing two choices arbitrarily if necessary. Use $s_2\ge4$. As long as
a prescribed involution remains, the count doubles since equal subset products
would give an identity on the symmetric difference. Afterwards the remaining
involution count is zero.

Also use these rows for $d\le15$ with noncommuting involutions. If there are two,
take them first. There are at most three by Lemma~\ref{lem:invs}. Three require
$d\ge13$ by the array in the proof of Lemma~\ref{lem:invs}, and a single edge in
the matching would give $5(d-2)>D(d)$ inclusive products. So three involutions in
this case are unmatched. Taking them first gives at least $1+3+6=10$ products by
injectivity of ordered pairs on the unmatched set, covering the scheduled third
choice and leaving no involutions.

Use rows 5--11 when $d\ge16$ and some two involutions do not commute. We may start with $s_3\ge10$ and at most $\floor{d/4}-3$ remaining
involutions. To see this when $q=\floor{d/4}$, at least three involutions must be
unmatched. Indeed if $q-2r_0\le2$, then $q+1+r_0\ge3q/2$, and the inclusive array
exceeds $d^2/4$ by at least $q^2/2-9/4>1$ (minimum at $d=4q+3$). Use three
unmatched letters. For smaller $q$, take a noncommuting pair. Then $s_2=b=5$ and
$\ell>20$. A greedy third choice gives $M\ge5-20/\ell>4$ by \eqref{eq:sum},
unless the stopping rule applies.

\begin{table}[htbp]
\caption{Gains in phases E and T in order of use, and bounds for each size range.}\label{tab:ranges}
\centering
\small
\setlength{\arraycolsep}{4.7pt}
$\begin{array}{@{}rcrlrrlrrrrr@{}}
\toprule
 \text{Row}& d&i&\mathrm{E}&S&Y&\mathrm{T}&w&\sum\mathrm{G}&\delta_{\min}&r&z\\
\midrule
1&8\text{--}12&3&3&7&4&4&3&3&6&2&2\\
2&13\text{--}17&4&4,6&14&8&6&3&22&4&3&3\\
3&18\text{--}25&6&4,7,8,8&31&11&8&3&43&4&5&5\\
4&26\text{--}51&8&4,7,11,12,13,13&64&17&13&3&104&10&16&13\\\midrule
5&16&3&\text{--}&10&10&7,7,7&3&33&10&4&0\\
6&17\text{--}20&5&7,8&25&11&8&4&35&18&1&1\\
7&21\text{--}26&6&8,9,10&37&13&10,9&4&51&12&2&2\\
8&27\text{--}30&6&8,11,12&41&17&13,13,12,12&4&87&38&1&1\\
9&31\text{--}35&7&9,13,14,15&61&20&15,15,14,14&5&116&8&2&2\\
10&36\text{--}40&8&9,14,15,17,18&83&24&18,17,17,17&5&166&6&2&2\\
11&41\text{--}51&8&9,14,17,19,20&89&27&20,20,20,19,19,19&13&175&48&2&0\\
\bottomrule
\end{array}$
\end{table}

We explain how to read Table~\ref{tab:ranges}. Here $S$ is a lower bound
for the number of prefix products and $B=m-i$ is a tail size.
The interval in a row is $[m,n]$. In rows 1--4 take $Q_-=Q_+=0$.
In rows 5--11 set $Q_-=\floor{m/4}-3$, $Q_+=\floor{n/4}-3$.
For $m\le d\le n$, start a running lower bound at $4$ after two choices or $10$
after three, as above. Choose greedily after any prescribed letters.
We divide the remaining choices into four phases, denoted by E, M, T and G.
In E and T, and in M for rows 1 and 2, take $g$ equal to the right side of
\eqref{eq:rounded}. Since $x$ is a positive integer, $x(L+1-x)/L\le x$
and $T(x)\le x^2/(2x-1)\le x$ give $g\le x$.
Thus doubling suffices at any prescribed step in E or M, as the other M
gains are also at most $S$. By the start of T, at least
$d-m+i\ge\floor{d/4}$ elements have been used in rows 1--4, so no
prescribed involutions remain.

Phase E ends at prefix length $i$. For each choice after $j$
letters use $c=m-j$, $Q=Q_-$ and $x=\min(\text{running bound},F(c))$. Add $g$
each time, reaching $S$. The same $L,k,x$ work for larger $d$ since the tail size
increases by one per unit of $d$ and its involution bound increases by at most
one. Thus the available lower bounds in \eqref{eq:bound} cannot decrease.

Phase M consists of $d-m$ choices, with $c$ decreasing from $d-i$ to
$B+1$. For rows 1 and 2 use $Q=Q_+$ and $x=\min(S,F(c))$.
For the other rows use Table~\ref{tab:mid} as explained below.
Order the gains by increasing $c$ and use the first $d-m$ in reverse order.

In phase T, for $c=B$ down to $Y+1$ take $Q=Q_+$
and $x=\min(S+\text{prior T gains},F(c))$. The M gains may be ignored in this
lower bound.

Phase G starts at $c=Y$, where $S+\sum{\rm T}\ge F(Y)$. From $c=Y$ down to
$w+1$ use \eqref{eq:gfinal} at $Q_+$. Finish with \eqref{eq:completion} at $c=w$.

Here $r=S-1+\sum{\rm T}+\sum{\rm G}+F(w)-D(m)$, and $z$ bounds the extra demand
$D(d)-D(m)-\sum{\rm M}$. Thus the planned lower bound is at least
$D(d)+r-z\ge D(d)$. To check the G sums one can group successive values in
threes. For instance row 11 uses, in order,
$$
 17,17,16,\quad15,15,14,\quad13,13,12,\quad11,9,8,\quad8,7.
$$
To verify any gain $g$ obtained from \eqref{eq:rounded}, it suffices to
check that the following integer is positive.
\begin{equation}\label{eq:delta}
 \delta=\begin{cases}
 x(L+1-x)-(g-1)L,&2x\le L+1,\\
 8kx^2-(g-1)\big[8k(2x-1)+(4x-2-2L+k)^2\big],&2x>L+1.
 \end{cases}
\end{equation}
To reduce the size of the intermediate integers, the second difference can equally be written
$$
 8(k-2g+2)x^2-(g-1)\big[8(3k-2L-2)x+(2L+2-k)^2-8k\big].
$$
The column $\delta_{\min}$ in Table~\ref{tab:ranges} gives the minimum
of \eqref{eq:delta} over E and T in each row, including also M in rows 1
and 2. For example, in row 1 the E gain is $3$ since
$4(13-4)-2\cdot12=12$. At $c=6$ the M gain is $4$ since
$72\cdot49-3[72\cdot13+11^2]=357$. At $d=10$ take the M gains for $c=7,6$, both
$4$, then T gain $4$ and G gain $3$. This gives $|\Pi(A)|\ge7+8+7-1+5=26\ge25$.

To check $z$, add the successive differences $D(c+i)-D(c+i-1)-g$ in
\emph{increasing} M order. The increment of $D(y)$ from $y-1$ is $y/2-1$ for even
$y$, $(y+1)/2$ for odd $y$. For rows 1 and 2 the M lists are $4,4,5,5$ and
$6,7,7,7$. The running losses are $1,1,2,2$ and $0,1,1,3$, respectively. Row 5
has no M gains.

It remains to justify the M gains for rows 3, 4 and 6--11.
For each interval in Table~\ref{tab:mid} take
$$
 Q'=\max(1,Q_+),\qquad g=\floor{(c+i-J)/2}+1 .
$$

\begin{table}[htbp]
\caption{Middle gains. A singleton interval needs only one endpoint check.}\label{tab:mid}
\centering
$\begin{array}{rrrrrrrr}
\toprule
 \text{Row}&a&b'&S&Q'&J& E(a)&E(b')\\\midrule
3&13&18&31&1&3&7856&3996\\
3&19&19&31&1&4&38196&--\\
4&19&43&64&1&3&68928&5760\\
6&13&15&25&2&3&7665&3087\\
7&16&20&37&3&3&7760&4528\\
8&22&23&41&4&3&8711&2518\\
8&24&24&41&4&4&66150&--\\
9&25&28&61&5&3&118564&134848\\
10&29&32&83&7&3&244928&322736\\
11&34&43&89&9&2&26432&97604\\
\bottomrule
\end{array}$
\end{table}
For $a\le c\le b'$ we have $F(c)\ge S\ge c$, $4c\ge9Q'+12$. At greedy steps we
may therefore use $b\ge S$, $L=2c-Q'$ and $k=4c/3$. Equations
\eqref{eq:sum}--\eqref{eq:layers} give
$$
 M\ge\frac{(2c/3)S^2}{(S+(Q'-1)/2)^2+(2c/3)(2c/3-Q')}.
$$
Indeed the same bound at $b$ increases with $b$, as both lower-order coefficients
in the denominator are nonnegative. To exceed $(c+i-J)/2$ we need
$$
 E(c)=48S^2 c-(c+i-J)\big[9(2S+Q'-1)^2+8c(2c-3Q')\big]>0.
$$
Dividing by $c$ gives an affine function minus $16c^2$ minus a positive multiple
of $1/c$, since $i>J$. Thus $E(c)/c$ is concave and the endpoint checks suffice.
The losses for even and odd $c+i$ follow by parity.
$$
 \begin{array}{c|rrr}
 J & 4&2&3\\ \hline
 \text{even}&0&-1&0\\
 \text{odd}&2&1&1
 \end{array}
$$

For $J=3$ the loss is one for odd $c+i$ and zero otherwise. The numbers
of odd values with $J=3$ in rows $3,4,6,7,8,9,10$ are $3,13,1,2,1,2,2$,
respectively. The final terms with $J=4$ add two in row 3 and zero in
row 8. Row 11 starts with $34+8=42$ even, so the alternating losses
$-1,1$ have maximum partial sum zero. This verifies the column $z$.

We finish the check of \eqref{eq:stopcheck} for the eleven rows. Define
$$
 \begin{array}{c|rrrrrr|c}
 c&4&5&6&7&8&9&c\ge10\\ \hline
 U(c)&3&4&4&5&6&6&c-3
 \end{array}
$$
Each scheduled gain is at most $U(c)$ at its actual tail size. Indeed,
in each row of Table~\ref{tab:ranges} the largest E gain, if any, is at
most $U(B+1)$, and the largest T gain is at most $U(Y+1)$. These bounds
suffice since $U$ is nondecreasing. The two short M lists satisfy the
bound directly. In Table~\ref{tab:mid}, $c\ge13$ and $i-J\le6$, so
$g\le\floor{(c+6)/2}+1\le c-3$. In phase G, \eqref{eq:gfinal} gives
$g\le\floor{2c/3}+1$, which suffices except at $c=6,9$. At these two
values the same formula gives $g\le2c/3$, since either $Q\le2$ or
$L\le2c-3$. The initial gains $1,2$ in rows 1--4 and $1,3,5$ in
rows 5--11 also satisfy the bound.

When $c>w$ letters remain, the contribution still to come in the
planned estimate, including the final $w$ letters, is bounded by
\begin{equation}\label{eq:insurance}
 F(w)+\sum_{y=w+1}^c U(y)
 \ \le\ F(3)+\sum_{y=4}^c U(y)
 \ \le\ 1+2F(c-1).
\end{equation}
The first inequality follows from $F(y)-F(y-1)\le U(y)$ for $y\ge4$. To check
both for the first few values use
$$
 \begin{array}{c|rrrrrr}
 y&4&5&6&7&8&9\\\hline
 F(y)-F(y-1)&2&2&2&2&3&5\\
 5+\sum_{j=4}^y U(j)&8&12&16&21&27&33\\
 1+2F(y-1)&11&15&19&23&27&33
 \end{array}
$$
For $y\ge10$, we have $F(y)=D(y)$, $D(y)-D(y-1)\le y-3$ and
$2[D(y-1)-D(y-2)]\ge y-3$ by parity. This proves \eqref{eq:insurance}.

Let $s$ be the running bound after $i=d-c$ choices. Since $r\ge z$,
$$
 D(d)\le s-1+F(w)+\sum_{y=w+1}^{c} U(y)
 \le s+2F(c-1)\le s_i+2F(c-1).
$$
This proves \eqref{eq:stopcheck} even for prescribed choices. If no stop
occurs, \eqref{eq:completion} at $w$ proves Proposition~\ref{prop:small}. \qed

\section*{Acknowledgement}
{\raggedright\noindent
This work is supported by the National Natural Science Foundation of China,
grant no. 12371335.}

\section*{Declaration of generative AI and AI-assisted technologies}
\noindent
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

% Align all lines of the address and email set by amsart.
\setlength{\parindent}{0pt}

\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{4pt}

\bibitem{Banakh}
T.~Banakh,
\href{https://mathoverflow.net/questions/396883/large-product-1-free-sets-in-finite-groups}{\emph{Large product-1-free sets in finite groups}},
MathOverflow, Question 396883 (2021).

\bibitem{BM}
M.~Brescia and E.~Mazumdar,
\emph{Combinatorial invariants for metacyclic groups},
\href{https://arxiv.org/abs/2611.11628v2}{\mbox{arXiv:2611.11628v2}}~(2026).

\bibitem{EE}
R.~B.~Eggleton and P.~Erd\H{o}s,
\href{https://doi.org/10.4064/aa-21-1-111-116}{\emph{Two combinatorial problems in group theory}},
Acta Arith. \textbf{21}~(1972), 111--116.

\bibitem{EH}
P.~Erd\H{o}s and H.~Heilbronn,
\href{https://www.renyi.hu/~p_erdos/1964-18.pdf}{\emph{On the addition of residue classes mod $p$}},
Acta Arith. \textbf{9} (1964),~149--159.

\bibitem{Ham}
Y.~O.~Hamidoune,
\href{https://www.numdam.org/item/AST_1999__258__281_0.pdf}{\emph{On small subset product in a group}},
Ast\'erisque \textbf{258} (1999), 281--308.

\bibitem{HLZ}
D.~Han, C.~Liu and Q.~Zhong,
\emph{Zero-sum free subset sums and Olson constants},
\href{https://arxiv.org/abs/2612.03591v2}{\mbox{arXiv:2612.03591v2}}~(2026).

\bibitem{Liu}
C.~Liu,
\emph{The minimum number of subset sums of a zero-sum-free set},
\href{https://arxiv.org/abs/2610.38373v2}{\mbox{arXiv:2610.38373v2}}~(2026).

\bibitem{Olson75}
J.~E.~Olson,
\href{https://doi.org/10.4064/aa-28-2-147-156}{\emph{Sums of sets of group elements}},
Acta Arith. \textbf{28} (1975), 147--156.

\bibitem{TV}
T.~Tao and V.~Vu,
\href{https://doi.org/10.1016/j.aim.2008.05.002}{\emph{John-type theorems for generalized arithmetic progressions and iterated sumsets}},
Adv. Math. \textbf{219} (2008), 428--449.
\href{https://arxiv.org/abs/math/0701005v2}{\mbox{arXiv:math/0701005v2}}.

\bibitem{TT}
R.~Tessera and M.~Tointon,
\emph{Balls in groups: volume, structure and growth},
\href{https://arxiv.org/abs/2403.02485v3}{\mbox{arXiv:2403.02485v3}}~(2026).

\end{thebibliography}
\end{document}